\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.15in,top=1.18in,bottom=1.12in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.065,0.175,0.255}
\definecolor{accent}{rgb}{0.015,0.345,0.34}
\definecolor{muted}{rgb}{0.29,0.35,0.4}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={Sharp Dimension Thresholds for Convergence in Entropic Optimal Transport},pdfauthor={Akram Younso (project director and contact)}}
\newtheoremstyle{result}{10pt}{10pt}{\itshape}{}{\bfseries\color{accent}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\st}{\mathop{\rm spt}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\KL}{\operatorname{KL}}

\newcommand{\osc}{\operatorname{osc}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\ee}{\mathrm e}
\newcommand{\smallhead}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\noindent{\color{accent}\sffamily\bfseries ANALYSIS AND PROBABILITY}
\par\vspace{11pt}
{\raggedright\noindent\color{ink}\fontsize{22}{25}\selectfont\bfseries
Sharp Dimension Thresholds for\\
Convergence in Entropic\\
Optimal Transport\par}
\vspace{8pt}
\noindent{\large\textbf{Akram Younso}}\quad{\small Project director and contact person}\\[2pt]
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}
\par\medskip
\noindent{\color{accent}\rule{\linewidth}{0.7pt}}
\par\medskip
\noindent\textbf{Abstract.}
For squared Euclidean distance we study what survives as the entropy penalty
vanishes, allowing arbitrary compactly supported probability measures. We
obtain two sharp thresholds. Every pair of marginals has convergent transport
plans exactly in dimension one. Every pair has uniformly convergent normalized
Schrödinger potentials exactly in dimensions one and two. The latter is equivalent
to a full large-deviation principle. In the plane the plan can oscillate even
though the exponential rates converge. In three dimensions the plan can be
unique in the limit while its potentials have an infinite-dimensional set of
limits. The local mechanisms extend to smooth costs with invertible mixed
Hessian. Additional results concern smooth curves, Brownian interpolation,
distance on trees, prescribed cluster sets for smooth costs, and the converse
from weak large deviations on Polish spaces.

\bigskip
\noindent{\bfseries\color{ink}Universal convergence for squared distance}\par
\smallskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\hline
\rule{0pt}{15pt}Ambient dimension & Plans & Normalized potentials & Full LDP\\[3pt]
\hline
\rule{0pt}{15pt}$1$ & Yes & Yes & Yes\\
$2$ & Can fail & Yes & Yes\\
$3$ and above & Can fail & Can fail & Can fail\\[3pt]
\hline
\end{tabular*}
\par\medskip
\noindent The quantifier is over all compactly supported marginals. Each
failure is an existence assertion. An absolutely continuous source for
quadratic transport has a unique optimal plan and hence plan convergence.

\bigskip
\noindent{\bfseries\color{ink}How to read the paper}\par
\smallskip
\noindent The shortest route through the main result is Sections
\ref{sec:basic}--\ref{sec:primal}, \ref{sec:track} and \ref{sec:area}.
The independent inverse problem in Section~\ref{sec:univ} asks how to choose
a smooth cost so that every prescribed limiting plan occurs and no others do.
Section~\ref{sec:polish} needs only the basic definitions.

\vfill
\noindent{\small\color{muted}The Lean supplement verifies the planar squared-cost scaling equations,
uniform potential convergence and large-deviation bounds. See Section~\ref{sec:formal}.}
\newpage

\section{Main results and context}\label{sec:intro}

A cost can admit several optimal ways to transport mass. Penalizing the
relative entropy of a plan makes the positive-temperature problem strictly
convex. Does decreasing the penalty pick out one optimum? A second question
concerns what happens far from typical pairs. Do their probabilities have
a definite exponential decay rate even when the plan itself fails to settle?

\begin{thm}[Dimension thresholds]\label{thm:main}
For $c(x,y)=|x-y|^2/2$ on $\R^d$ with $d\ge1$, the universal convergence
statements on the first page hold. More generally, let $c$ be $C^2$ on a product
of open boxes in $\R^d$ with invertible mixed Hessian everywhere. For compactly
supported marginals in these boxes the same table holds, with each failure
realizable in arbitrarily small product neighborhoods of any interior point.
\end{thm}
\begin{proof}
The positive entries follow from Section~\ref{sec:cut} and
Corollary~\ref{cor:ldp}. Theorems~\ref{thm:plane} and \ref{thm:rough}
give the two counterexamples. These theorems use only a mixed minor of
the indicated size at one point.
\end{proof}

Three ideas account for the difference between the columns. For the potentials,
a balance law across separated cuts rules out gaps in the range of a difference
of two candidates. In dimension two, a quadratic bound on this difference
then forces it to be constant. For the plans, a cycle of contacts can have
different finite scaling matrices at arbitrarily close spatial scales. This
changes the proportions of the optimal matchings without changing their
leading exponential costs. In dimension three a curve can have squared chord
length comparable to its parameter increments. This allows antisymmetric cost
increments to accumulate while the transverse width of the plan goes to zero.

\smallhead{Relation to previous work}
The compactness and large-deviation questions are developed in
Bernton--Ghosal--Nutz \cite{BGN} and Nutz--Wiesel \cite{NW}.
Uniqueness of the ordinary dual optimizer implies convergence of the normalized
potentials. See also Staudt--Hundrieser--Munk \cite{SHM} and Ford \cite{Ford}
for uniqueness results. The balanced cut argument also treats nonunique
ordinary dual optimizers. Gwóźdź \cite{Gwozdz} proves connectedness of the
primal cluster set in a general Polish setting and gives a compact Lipschitz
example with more than one limit using a Cantor group. Alternating scales
also occur in statistical mechanics, for example in van Enter--Ruszel
\cite{ER}. Our planar argument instead fixes the cost locally and varies
the supports. The inverse theorem keeps the marginals and the zero relation
fixed. Neither construction uses an arithmetic or tensor inequality.
\par\medskip
\noindent{\small\color{muted}All topological statements about measures below
use weak convergence unless another topology is specified.}

\section{The compact problem}\label{sec:basic}

Let $X,Y$ be the compact metric supports of Borel probabilities $\mu,\nu$, let
$\lambda=\mu\otimes\nu$, and let $\Pi$ be the set of couplings. All costs in the paper
are continuous and real valued. We use natural logarithms. Write
\[
  \pi_\eps=\arg\min_{\pi\in\Pi}
  \left\{\int c\dd\pi+\eps\KL(\pi\Vert\lambda)\right\},
  \qquad
  \KL(\pi\Vert\lambda)=\int\log(d\pi/d\lambda)\dd\pi,
\]
with value $+\infty$ for the entropy unless $\pi\ll\lambda$.
A potential pair will be normalized by $\int f\dd\mu=0$.
The two other objects of interest are
\begin{equation}\label{eq:scaling}
 \frac{d\pi_\eps}{d\lambda}(x,y)=
 \exp\big((f_\eps(x)+g_\eps(y)-c(x,y))/\eps\big),
 \qquad I_\eps=c-f_\eps-g_\eps .
\end{equation}
Here and below a function of $x$ or $y$ alone is pulled back to the product without
further notation. Adding such functions to a cost leaves $\pi_\eps$ unchanged,
translates the pair by those functions up to normalization, and leaves $I_\eps$
unchanged. This freedom will be useful in the constructions.

\begin{lem}[Compact facts]\label{lem:basic}
The pair in \eqref{eq:scaling} exists, is continuous, and is unique with our
normalization. The plans and the normalized pairs are continuous in $\eps>0$
in the weak and uniform topologies, respectively. Their joint cluster set at
zero is nonempty, compact and connected. Every limit plan is optimal for the
unregularized cost. Every limit pair satisfies
\[
 f+g\le c,\qquad f(x)+g(y)=c(x,y)
 \quad\text{on the support of \emph{every} optimal plan}.
\]
\end{lem}
\begin{proof}
We include the compact argument for clarity. For $g\in C(Y)$ set
$F(g)(x)=-\eps\log\int\exp((g(y)-c(x,y))/\eps)\dd\nu(y)$,
and define $G(f)$ symmetrically. Both are continuous in the sup norm.
Differences of $F(g)$ at $x,x'$ are bounded in absolute value by
$\sup_y |c(x,y)-c(x',y)|$, independently of $g,\eps$. The normalized composition
$F G$ followed by subtraction of the mean maps the compact convex set of
mean-zero functions obeying this bound into itself. Schauder's fixed point theorem
gives $f_\eps$. With $g_\eps=G(f_\eps)$, one marginal equation holds and the other
is constant after division by the prescribed marginal. Total mass forces that
constant to be one. For a finite-entropy competitor the excess objective is exactly
$\eps\KL(\pi\Vert\pi_\eps)$. This proves optimality and uniqueness. Full support
then gives uniqueness of the normalized factors.
The modulus bound and the formula for $G$ give simultaneous compactness, and
passing to limits at positive temperatures gives continuity. The same proof gives
weak continuity in the cost for uniform convergence at fixed positive temperature.

Any coupling is approximated weakly by replacing its restrictions to the rectangles
of fine finite partitions by constant densities on them, preserving the mass of
each rectangle. These approximations have finite entropy and the correct marginals.
Comparison thus shows that the regularized values tend to the optimal cost and all
limit plans are optimal. If a limiting pair violated $f+g\le c$, an open rectangle
of positive reference mass would acquire divergent mass. Integrating
\eqref{eq:scaling} in logarithmic form against $\pi_\eps$ shows that
$\int f_\eps\dd\mu+\int g_\eps\dd\nu$ equals the regularized value.
Consequently the limiting slack integrates to zero against any optimum, which
proves the support assertion. Finally the cluster set is the nested intersection
of the compact connected closures of the images of $(0,1/n]$.
\end{proof}

A large-deviation principle (LDP) here always has speed $1/\eps$ and is on the
compact product of the supports. Its lower bound on open sets $G$ is
$\liminf\eps\log\pi_\eps(G)\ge-\inf_G I$, and the reverse upper bound holds on
closed sets with $\limsup$. The rate is lower semicontinuous.

\begin{cor}[Rates and potentials]\label{cor:ldp}
Along every sequence on which the normalized pairs converge uniformly, the
plans satisfy an LDP with the continuous rate $I=c-f-g$. A full LDP is equivalent
to convergence of the normalized pairs.
\end{cor}
\begin{proof}
Uniform convergence of $I_\eps$ gives the upper bound by integration. For the
lower bound take a small open neighborhood in $G$ of a point with nearly minimal
rate and use full support. A full LDP must have the same rate on all subsequences,
by uniqueness of the rate (apply the bounds on shrinking balls and their closures).
Equality of the sums $f+g$ implies equality of the normalized pairs. Compactness
finishes the proof.
\end{proof}
These facts specialize results of Nutz and Wiesel \cite{NW} and the compact
large-deviation theory in \cite{BGN}. Weak convergence of the plans alone
will turn out to be logically independent of convergence of the pairs.

\section{Balanced cuts and dimension two}\label{sec:cut}

Fix an optimal plan $\gamma$, and set $E=\st\gamma$. Its projections are $X,Y$.
Call a continuous optimal pair \emph{balanced} if its slack $I=c-f-g$ satisfies
\begin{equation}\label{eq:cut}
 \min_{A\times B^c} I=\min_{A^c\times B} I
\end{equation}
whenever $A\subset X$, $B\subset Y$ are both closed and open in their supports
and $0<\mu(A)=\nu(B)<1$.

\begin{lem}[No gap in the difference]\label{lem:gap}
Every limit pair is balanced. If $(f,g),(\tilde f,\tilde g)$ are balanced, the range
of $h=f-\tilde f$ on $X$ is an interval.
\end{lem}
\begin{proof}
Every coupling assigns equal masses to the two crossing rectangles. For a limit
pair take $\eps\log$ of these masses along the defining subsequence and use
Corollary~\ref{cor:ldp} on the two open and closed sets. This proves balance.
On $E$ one has $h(x)=k(y)$ for $k=\tilde g-g$. If the range had a gap, choose
$a<b$ bracketing that gap with all values in $(-\infty,a]\cup[b,\infty)$ and
both sides attained. The sets $A=\{h\ge b\},\,B=\{k\ge b\}$ meet the hypotheses
by full support and the coupling $\gamma$. Now $I=\tilde I-h+k$ is at least
$b-a$ lower than $\tilde I$ on $A\times B^c$ and at least $b-a$ higher on
$A^c\times B$. This contradicts balance for both pairs.
\end{proof}

The next elementary version of a critical-value estimate is useful because
the set on which it is used can be very irregular.
\begin{lem}\label{lem:sard}
For an arbitrary $D\subset\R^2$, if $|u(z)-u(z')|\le C|z-z'|^2$ on $D$,
then $u(D)$ has Lebesgue outer measure zero.
\end{lem}
\begin{proof}
After division by a positive constant take $C=1$. For a half-open square
$Q$ of side $a>0$, set
\[
  R(Q)=\frac{|u(D\cap Q)|^*}{a^2},\qquad M=\sup_Q R(Q),
\]
where $|\cdot|^*$ denotes outer length. The diameter estimate gives $M\le2$.
If $M>0$, fix an integer $N$ with $32/N<M$. Split any $Q$ into $N^2$
half-open squares of side $r=a/N$.

If one square is empty of $D$, subadditivity gives
$R(Q)\le(1-N^{-2})M$. Otherwise choose a representative of $D$ in each
square. From a fixed corner square to any other there is a path of at most
$2(N-1)$ horizontal and vertical steps. Include a final step to any
point of $D$ in the last square. Each step changes $u$ by at most $8r^2$,
since neither coordinate changes by more than $2r$. All values in the
parent therefore lie within $16Nr^2$ of the fixed representative's value.
This interval has length $32Nr^2$.
Dividing by $a^2=N^2r^2$ gives $R(Q)\le32/N$. Both bounds are strictly below $M$, uniformly in $Q$,
contradicting its definition. A countable cover finishes the proof.
\end{proof}

\begin{thm}[Selection of the dual pair]\label{thm:positive}
Suppose $X,Y\subset\R^d$, $d\le2$, and $c$ is $C^2$ near the product.
If the mixed Hessian $c_{xy}$ is invertible on $E$, there is exactly one
normalized balanced pair. The normalized Schrödinger potentials converge
uniformly to it, and the plans satisfy a full LDP.
\end{thm}
\begin{proof}
For two points $(x,y),(x',y')\in E$ put
\[
  D_c=c(x,y')+c(x',y)-c(x,y)-c(x',y').
\]
This is a sum of the two crossed slacks for either pair. It is nonnegative, and
$|h(x)-h(x')|\le D_c$ since the change of a crossed slack is the signed
difference of the two $h$ values. For $c=\frac12|x-y|^2$ this gives
\[
 |h(x)-h(x')|\le(x-x')\cdot(y-y')
       \le \tfrac14 |(x+y)-(x'+y')|^2 .
\]
Thus $h$ factors on $E$ through a quadratically continuous function of $x+y$.

In general, independent linear changes of coordinates at any given contact make
$c_{xy}=-\mathrm{Id}$ there. In a small closed product box the rectangular
increment formula gives, with $a=x-x'$, $b=y-y'$ in the new coordinates,
$|D_c-a\cdot b|\le |a||b|/2$. Consequently $|a+b|^2\ge
(|a|^2+|b|^2)/2$ and $D_c\le 3|a+b|^2/2$.
On each of finitely many such boxes covering $E$ the same factorization holds.
Lemma~\ref{lem:sard} (embed a line in the plane if necessary) gives a null
range. By Lemma~\ref{lem:gap} this range is a singleton. Normalization, followed
by Lemma~\ref{lem:basic} and Corollary~\ref{cor:ldp}, proves the result.
\end{proof}

\smallhead{A criterion in all dimensions}
For the quadratic cost the same proof works when the midpoint set
$\{(x+y)/2:(x,y)\in E\}$ is countably $2$-rectifiable up to a set of zero
two-dimensional Hausdorff measure. Indeed a Lipschitz parametrization pulls
the quadratic estimate back to a subset of the plane, where one may take
bounded pieces and extend to their closures. A Hausdorff-null remainder has
null image by the diameter bound. This includes every midpoint set of
Hausdorff dimension below two.

\smallhead{The one-dimensional plan}
On intervals where $c_{xy}$ has fixed strictly negative sign, the rectangular
increment gives $(x-x')(y-y')\ge0$ on $E$. Hence for any thresholds the two
events $x\le a$ and $y\le b$ are nested modulo null sets under $\gamma$.
The joint distribution function is the minimum of the two marginal distribution
functions. Positive sign is reduced to negative by reflecting $y$. This proves
uniqueness and plan convergence in dimension one, including atomic marginals.

\section{An oscillating plan in the plane}\label{sec:primal}

\begin{thm}\label{thm:plane}
At any interior point where a $C^2$ cost has mixed Hessian of rank at least two,
there are atomless compactly supported marginals in arbitrarily small prescribed
neighborhoods of the two coordinates for which $\pi_\eps$ fails to converge.
In particular, this happens for squared distance in the plane, where the dual
potentials nevertheless converge.
\end{thm}

The proof uses four source arcs and four target arcs. Each source arc touches
two target arcs at equal parameter. At some temperatures a pair of very close
parameter values looks like a single value. At others, resolving the two values
changes the relative masses on the two matchings around the cycle.

\subsection{Finite scaling inside small sets}
Let $G$ be a finite bipartite graph. Given positive weights $K_{ij}$ on its
edges and positive probability vectors $a,b$ admitting a feasible matrix
strictly positive on every edge, write $\mathcal S_G(K;a,b)$ for the unique
matrix $P$ with these margins of the form $P_{ij}=u_i K_{ij}v_j$ on $G$
and zero elsewhere, with positive factors. Indeed minimize
$\sum P_{ij}\log(P_{ij}/K_{ij})$ with the given margins. Moving toward a
strictly positive feasible matrix excludes zeros by the infinite one-sided
slope, and finite-dimensional multipliers give the asserted form.
Strict convexity proves uniqueness.

\begin{lem}[Local scaling]\label{lem:local}
Suppose for each $n$ we have disjoint parent sets on the two sides, indexed by
$B$, of matching masses $m_B>0$, with $\sum_B m_B\le1$. Split each parent into
finitely many cells with relative masses $a_B,b_B$. Retain the rectangles
within matched parents corresponding to edges of a fixed $G$. Suppose
\begin{enumerate}
\item the total mass in the source parents sent outside the retained rectangles
and the total mass received in the target parents from outside them both tend
to zero,
\item on each retained rectangle the density relative to the product reference
is a positive row factor times a positive column factor times
$K_{B,ij}+o(1)$, with uniform error,
\item the triples $(K_B,a_B,b_B)$ stay in a compact family of positive weights
and margins with a strictly positive feasible matrix on $G$ for each triple.
\end{enumerate}
Then the retained masses in each parent agree with
$m_B\mathcal S_G(K_B;a_B,b_B)$ up to errors whose absolute sum tends to zero.
\end{lem}
\begin{proof}
After integration on the rectangles and division by $m_B$ the entries still
have the form $u_i(K_{B,ij}+o(1))v_j$, with new positive factors, since the
weighted average of the error has the same bound. The sum of the two relative
margin deficits, averaged with weights $m_B$, tends to zero.

For a sequence of parents whose relative deficits vanish, extract limits
of the triples and of the normalized matrices. The latter limit $P$ has the
desired margins. Every even cycle satisfies the identity equating the
products of $P_{ij}/K_{ij}$ on its two alternating edge sets. If some entry
were zero, subtract $P$ from a strictly positive feasible matrix. Orient
positive differences from rows to columns and negative differences in reverse.
The absolute differences give a circulation, so the missing edge lies on a
directed cycle. Its negative-difference edges all have positive $P$, violating
the identity. Thus $P$ is positive. Taking logarithms along a spanning forest
and then using the cycle identities on the remaining edges gives the factorization.
This also proves continuity of $\mathcal S_G$ in the stated family. Compactness
makes the conclusion uniform at small deficits. Parents with deficit greater
than a fixed threshold have vanishing total weight, proving the claim.
\end{proof}

\subsection{Building the contact cycle}
By taking two-dimensional affine slices, rescaling both variables near the
given point and dividing the cost by the square of the scale, we may assume
that the cost is arbitrarily close in $C^2$ to $-x\cdot y$ on fixed bounded
boxes. Indeed subtract the pure terms $c(x,0)+c(0,y)-c(0,0)$ in centered
coordinates, use linear maps reducing the chosen mixed minor to $-\mathrm{Id}$,
and apply continuity of the second derivatives. Multiplication by a positive
constant only rescales temperature.

Indices are taken modulo four. Let $a_i$ be the four unit coordinate directions
in cyclic order, starting at $(1,0)$. Set $b_i=a_i+a_{i+1}$. With the model
cost, the two edges $(i,i),(i+1,i)$ incident to column $i$ have cost $-1$,
and all other entries are $1$. Write $G$ for these eight edges. For a nearby
cost we first arrange
\begin{equation}\label{eq:cycle}
 \sum_i [c(a_i,b_i)-c(a_{i+1},b_i)]=0 .
\end{equation}
Only $b_0$ needs to move slightly in the direction $a_1-a_0$, since the
directional derivative of the left side in the model is $2$. Equation
\eqref{eq:cycle} allows row and column constants $u_i(0),v_j(0)$ with
$u_i(0)+v_j(0)=c(a_i,b_j)$ on $G$, by successive solution around the cycle.
The other slacks stay strictly positive by continuity.

Let $J$ be rotation by $\pi/2$. From $x_i(0)=a_i$, $y_j(0)=b_j$ solve
\begin{align*}
 x_i'&=p_i J
    [c_x(x_i,y_{i-1})-c_x(x_i,y_i)],\\
 y_j'&=q_j J
    [c_y(x_j,y_j)-c_y(x_{j+1},y_j)] ,
\end{align*}
where $p_i,q_j>0$. These $C^1$ vector fields give short embedded arcs,
disjoint on each side. Along each edge the first-variable derivative paired
with $x_i'$ is independent of the incident column, and the second-variable
derivative paired with $y_j'$ is independent of the incident row. Use these
as $u_i',v_j'$ to extend the constants along the arcs. Then
\[
  D_{ij}(s,t)=c(x_i(s),y_j(t))-u_i(s)-v_j(t)
\]
vanishes with both first derivatives at $s=t$ on each edge. At the model
initial data the velocities are $p_i J(b_i-b_{i-1})$ and
$q_j J(a_{j+1}-a_j)$. Therefore on $G$ the initial values of
\[
 H_{ij}(s,t)=-\partial_s\partial_t D_{ij}(s,t),\qquad
 h_{ij}(s)=H_{ij}(s,s)/2
\]
are $2p_iq_j$ and $p_iq_j$, respectively. Indeed $b_i-b_{i-1}=2a_{i+1}$, so for $i=j$ and $i=j+1$ alike,
\[
 (b_i-b_{i-1})\cdot(a_{j+1}-a_j)=2 .
\]
The common rotation preserves this dot product.
For sufficiently small perturbations and short common interval $[0,L]$
all the $H_{ij}$ on $G$ are bounded above and below by positive constants.
Integrating the mixed derivative over a triangle now gives, uniformly,
\begin{equation}\label{eq:tangent}
  D_{ij}(s,t)\asymp |s-t|^2,\qquad
  D_{ij}(s,t)=h_{ij}(s)|s-t|^2+o(|s-t|^2)
  \quad ((i,j)\in G).
\end{equation}
For instance for $s<t$ integrate $H_{ij}(v,w)$ over $s\le v\le w\le t$.
The nonedges still have uniformly positive slack. All uses of $\asymp$
denote two-sided bounds by fixed positive multiples.

\subsection{Two temperatures and the limiting plans}
Let $l_n=\ell\,2^{-n^2}$ for $n\ge1$ with $0<\ell<L$, and let $\rho$ be
the law of $s=\sum_{n\ge1}l_n\xi_n$ with independent fair bits $\xi_n$.
The support is in $[0,L]$ and the expansion is unique by separation.
Use the uniform mixture of the four pushforwards of $\rho$ on each side.
The zero-slack plans include both perfect matchings with $s=t$.

At temperature $\eps_n=l_n^2$ group the parameters by the first $n-1$ bits.
Each parent has mass $2^{1-n}$ including all four labels. Its cells are labeled
by $(i,\xi_n)$ on the left and $(j,\xi_n')$ on the right. Edges connect
every pair of bits whenever $(i,j)\in G$. In such a rectangle the kernel
$\exp(-D_{ij}/\eps_n)$ differs uniformly by $o(1)$ from
\[
 K_{i\alpha,j\beta}=
   \begin{cases}
    1&\alpha=\beta,\\
    \exp(-h_{ij}(s_B))&\alpha\ne\beta,
   \end{cases}
\]
where $s_B$ is the prefix sum. This follows from \eqref{eq:tangent} and
$\sum_{m>n} l_m=o(l_n)$.

\smallhead{Controlling the discarded mass}
Write $E_n$ for the union of retained rectangles and $D$ for the slack.
Subtracting the two marginal potentials from the cost changes the
objective by a constant. For comparison, match the label and the first
$n$ bits and couple the remaining tails independently. Each of the
$4\cdot 2^n$ matched cells has mass $1/(4\cdot 2^n)$, so the density
on their matched products is $4\cdot 2^n$. Within a cell the parameters
differ by $O(l_{n+1})$. Optimality and nonnegativity of relative entropy
therefore give, at either temperature,
\[
 \int D\,\dd\pi_\eps\le C l_{n+1}^2+\eps(n+2)\log 2 .
\]
On a nonedge the slack is bounded below by a positive constant. On
an edge between different parents, the first unequal bit precedes $n$,
so separation gives $|s-t|\ge l_{n-1}/2$ for large $n$. Thus
\eqref{eq:tangent} gives $D\ge c l_{n-1}^2$ everywhere off $E_n$.
Writing $r_n=l_n/l_{n-1}=2^{1-2n}$, we obtain
\[
 \pi_{\eps_n}(E_n^c)=O(n r_n^2),\qquad
 \pi_{\eps_n'}(E_n^c)=O(n r_n),\qquad \eps_n'=l_n l_{n-1}.
\]
Both bounds tend to zero. These are total errors, already summed over
all parents. At the second temperature $D/\eps_n'=O(r_n)$ uniformly
on $E_n$, so the retained kernel converges uniformly to one.

\smallhead{Recovering the matching weights}
Apply Lemma~\ref{lem:local}. The two bit values can be flipped simultaneously,
so after summing over them the finite scaling is that of the edge weights
\[
 M_{ij}(s)=1+\exp(-h_{ij}(s))
\]
with uniform four-point margins. Indeed lifting the row and column factors
of this smaller scaling gives the entries
$u_i K_{i\alpha,j\beta}v_j/2$ if the smaller matrix is $u_i M_{ij}v_j$.
For fixed $\alpha$ the sum over $\beta$ of the kernel is $M_{ij}$,
and likewise with the bits reversed. Thus every new margin is $1/8$,
and summing both bits restores the smaller matrix. At $\eps_n'$ the weights
are all $2$. A matrix on the cycle with uniform margins puts $w/4$ on $(i,i)$
and $(1-w)/4$ on $(i+1,i)$. Take the product of the four diagonal entries divided by the product
of the other four entries. Each row factor and each column factor
occurs once above and once below, so cancellation gives
\begin{equation}\label{eq:odds}
  \left(\frac{w(s)}{1-w(s)}\right)^4
  =\frac{\prod_i M_{ii}(s)}{\prod_i M_{i+1,i}(s)} .
\end{equation}
Thus the weak limits choose the first matching with conditional probabilities
$w(s)$ and $1/2$, respectively, at the common parameter $s\sim\rho$.
To see weak convergence, replace each test function on a retained rectangle by
its value at the prefix on the two arcs. Uniform continuity makes the integrated
error tend to zero. The same replacement for the proposed limit works since
$w$ is continuous.

Take $p_0=q_0=1/10$ and the other speeds equal to $10$. At the model initial
point the right side is
\[
 \frac{(1+\ee^{-1/100})(1+\ee^{-100})}{(1+\ee^{-1})^2}>1
\]
(using $\ee^{-1}<3/8$ and $\ee^{-1/100}>99/100$).
The inequality persists on the entire short interval for small perturbations.
The two limits are distinct, proving Theorem~\ref{thm:plane}. \hfill$\square$

\section{Smooth curves in three dimensions}\label{sec:curves}

\begin{thm}\label{thm:curves}
There are two disjoint congruent $C^\infty$ embedded circles in $\R^3$ for
which normalized arclength measures have nonconvergent entropic plans for
$c(X,Y)=|X-Y|^2/2$. Every unregularized optimal coupling is singular relative
to the product of the marginals.
\end{thm}

\begin{proof}
Put $m=11/2$, $d=9/2$, and write $r(\phi)=m+d\cos\phi$,
$u(\phi)=\sin\phi$. Let $\theta:[-1,1]\to[0,1]$ be smooth and strictly
increasing, with positive derivative at the endpoints. We specify it below.
Consider the curves
\[
 P_\pm(\phi)=r(\phi)
 \big(\cos\theta(u(\phi)),\,\sin\theta(u(\phi)),\,\pm 1\big).
\]
The radius and angle recover both sine and cosine of $\phi$. The derivative
of the radius is nonzero except at $0,\pi$, where the angular derivative
is nonzero. These are therefore embedded circles, exchanged by reflection in
the horizontal plane. Their arclength laws in the parameter are identical.
After subtracting functions of the individual variables the cost is
\begin{equation}\label{eq:cone}
 -P_+(\phi)\cdot P_-(\psi)
   = r(\phi)r(\psi)\big[1-\cos(\theta(u)-\theta(v))\big],
 \qquad v=\sin\psi.
\end{equation}
This slack vanishes exactly for $u=v$, which a coupling can achieve.
The angular law is atomless, so this set has product measure zero.

\smallhead{Angles on a positive-length Cantor set}
Take $0<a<1/2$ small. Starting with $[-a,a]$ remove centrally from each
surviving interval at step $n\ge1$ a fraction $2^{-n-1}$ of its length.
The compact remainder $F$ has positive length, and step-$n$ gaps have
length comparable to $4^{-n}$. The normalized length on $F$ gives the left
and right choices independent fair bits. As before put $l_n=\ell 2^{-n^2}$
for small $\ell>0$. Give each step-$n$ gap a positive smooth bump in its
interior, flat at both ends, of integral
$l_n-\sum_{j>n} l_j$. Use rescalings of the same bump. The $k$th derivatives
of these bumps are bounded by $C_k l_n4^{n(k+1)}$.
Consequently their sum, extended by zero on $F$, is smooth and flat there.
Extend this derivative positively outside $[-a,a]$, flat at $\pm a$ and
positive at $\pm1$, and integrate to obtain $\theta$ with range in $[0,1]$.
In particular $\theta'=0$ on $F$. On $F$ the angles equal
$\theta(-a)+\sum l_n\xi_n$. Indeed the total assigned variation in a parent
of depth $n$ is $\sum_{j>n}l_j$, by telescoping the gap integrals, and
switching from its left child's left endpoint to the right child's left
endpoint adds $l_{n+1}$.

\smallhead{The two branches}
In the $u$ coordinate the radii are
$r_i(u)=m\pm d\sqrt{1-u^2}$, ordered increasingly, for $i=1,2$.
Before normalization the two length densities for $-1<u<1$ are
\[
 \sqrt{2r_i'(u)^2+r_i(u)^2\theta'(u)^2}.
\]
On $F$ they agree and are $\sqrt{2}d |u|/\sqrt{1-u^2}$. Hence $F$ carries
positive marginal mass with conditionally uniform branch labels. The
conditional bit masses in a depth-$(n-1)$ parent converge uniformly to
$(1/2,1/2)$ on $F\cap\{|u|\ge \delta\}$ for fixed $\delta>0$, in the sense
of parents wholly in this region. This follows by uniform continuity and
a positive lower bound for the common density there. Discarding parents
meeting $(-\delta,\delta)$ costs a mass tending to zero as $\delta\downarrow0$
after $n\to\infty$.

\smallhead{Control of other angles}
Use the two temperatures $l_n^2$ and $l_n l_{n-1}$. In either case a comparison
coupling samples independently within matched angular intervals of length
at most $\sqrt{\eps}$ from a uniform mesh. Its entropy is at most
$\log(1+\eps^{-1/2})$, and its mean slack is $O(\eps)$. The minimizer thus
has mean squared angular separation $O(\eps\log(1/\eps))$, by
\eqref{eq:cone}. The resulting mass between distinct depth-$(n-1)$ parents
in $F$ is $o(1)$, since $n^2 l_n/l_{n-1}\to0$.
There is also $o(1)$ mass crossing between $F$ and its complement. Indeed
approximate $\ind_F$ in the common marginal $L^1$ by a continuous function
of $u$, then use that every limit has $u=v$. This step uses fixed marginals
and does not require the boundary of $F$ to have measure zero.

Apply Lemma~\ref{lem:local} on the retained parents in $F$, with both branches
and both next bits as cells on each side. All four branch pairs are allowed.
At $\eps=l_n^2$ the kernel is $1+o(1)$ on equal next bits and
$\exp(-r_i(u)r_j(u)/2)+o(1)$ on distinct next bits, uniformly within a parent
with representative $u$. At $\eps=l_n l_{n-1}$ all entries tend to $1$.
Continuity of finite scaling permits replacing the bit margins by fair ones.
As in Section~\ref{sec:primal}, the limiting conditional probability $w$ of
equal branches on $F$ at the first temperature satisfies
\[
 \left(\frac{w(u)}{1-w(u)}\right)^2
    =\frac{(1+\ee^{-r_1(u)^2/2})(1+\ee^{-r_2(u)^2/2})}
        {(1+\ee^{-r_1(u)r_2(u)/2})^2}.
\]
At the second it is $1/2$. At $u=0$ the two radii are $1,10$, so the displayed
ratio is strictly greater than $1$. Choose $a$ small enough to preserve this
inequality throughout $[-a,a]$.

More explicitly, the probabilities of the event that the source belongs to
$F$ and the two branches agree tend to the integrals of these two functions
against the source $u$-law restricted to $F$, by first fixing $\delta$ and
then taking $\delta\downarrow0$. This event is a finite union of measurable
rectangles. Its probabilities are continuous on the set of couplings in the
weak topology, by approximating each side's indicator in its fixed marginal
$L^1$ by continuous functions bounded by one. The two limiting probabilities
are unequal. Thus the plans cannot converge.
\end{proof}

Smoothness here is intrinsic to the supports. These measures are singular
in ambient volume. In particular the example is consistent with uniqueness
for quadratic transport from an absolutely continuous source.

\section{Recovering a potential from short displacements}\label{sec:track}

This section gives an estimate in the opposite direction. A local
asymmetry that is only of order $\eps$ at the typical displacement can
produce a macroscopic change of the potentials. The point is to recover
the sum of many small differences, even though the plan converges to the
diagonal.

Work on $[0,1]$ with Lebesgue marginals. Suppose
\[
  C(s,t)=S(s,t)+A(s,t),\quad S(t,s)=S(s,t),\; A(t,s)=-A(s,t),
  \quad a|s-t|\le S(s,t)\le b|s-t|
\]
with $a>0$, finite $b$, and continuous costs. Let $\sigma_\eps$ be the
entropic plan for $S$ and $\pi_\eps$ that for $C$.

\begin{lem}[Tracking]\label{lem:track}
Suppose $|A(s,t)|\le a|s-t|/4$, and let $p_\eps$ have zero mean and Lipschitz
constant at most $a/4$. Put
$R_\eps(s,t)=A(s,t)-p_\eps(t)+p_\eps(s)$. If, for every $M<\infty$,
\begin{equation}\label{eq:local}
 \sup_{|s-t|\le M\eps}|R_\eps(s,t)|/\eps\longrightarrow0 ,
\end{equation}
then
\[
  \KL(\sigma_\eps\Vert\pi_\eps)+\KL(\pi_\eps\Vert\sigma_\eps)\to0,
  \qquad
  \|f_\eps+p_\eps\|_\infty+\|g_\eps-p_\eps\|_\infty\to0 .
\]
\end{lem}

\begin{proof}
By symmetry $\sigma_\eps$ has density
$u_\eps(s)u_\eps(t)\exp(-S(s,t)/\eps)$. For any interval $I$ of length at
most $\eps$, $\ee^{-b}(\int_I u_\eps)^2\le |I|$. Partitioning the domain on
each side of $s$ into intervals of length $\eps$ and summing a geometric series
gives
\[
 \int u_\eps(t)\ee^{-S(s,t)/\eps}\dd t\le C_0\sqrt{\eps}.
\]
The marginal equation first gives $u_\eps(s)\ge c_0/\sqrt{\eps}$, and then,
integrating over $|t-s|\le\eps$, gives $u_\eps(s)\le C_1/\sqrt{\eps}$ for
$0<\eps<1$. In particular
\begin{equation}\label{eq:density}
 c_1\eps^{-1}\ee^{-b|t-s|/\eps}
 \le \frac{d\sigma_\eps}{ds\,dt}
 \le C_2\eps^{-1}\ee^{-a|t-s|/\eps}.
\end{equation}

Write $D_+=\KL(\pi_\eps\Vert\sigma_\eps)$ and
$D_-=\KL(\sigma_\eps\Vert\pi_\eps)$. Subtract the log densities and
integrate against the difference of the plans. All one-variable terms vanish,
and $\sigma_\eps$ integrates the antisymmetric remainder to zero. Hence
\begin{equation}\label{eq:KL}
 D_++D_-=-\int R_\eps/\eps\dd\pi_\eps
 \le \frac{1}{\eta} D_+
   +\frac{1}{\eta}\log\int\ee^{-\eta R_\eps/\eps}\dd\sigma_\eps
 \qquad(1<\eta<2).
\end{equation}
The inequality follows by nonnegativity of entropy relative to the normalized
exponential tilt of $\sigma_\eps$. The last integral tends to one. Indeed
\eqref{eq:local} deals with $|t-s|\le M\eps$, and the remaining integral is
bounded by a constant times $\exp(-a(1-\eta/2)M)$ by \eqref{eq:density}.
This proves both entropy limits. Likewise
$\int |R_\eps|/\eps\dd\sigma_\eps\to0$.

For $L=\log(d\pi_\eps/d\sigma_\eps)$, we have
$\int L_+\dd\sigma_\eps\le\int(\ee^L-1)_+\dd\sigma_\eps\to0$ by Pinsker's
inequality, and $\int L\dd\sigma_\eps=-D_-\to0$. Thus $L$ goes to zero
in $L^1(\sigma_\eps)$. Taking its antisymmetric part, writing
$D=(f_\eps-g_\eps)/2$ and $v=D+p_\eps$, gives
\[
 \frac{L(s,t)-L(t,s)}2
   =\frac{v(s)-v(t)-R_\eps(s,t)}{\eps}.
\]
Consequently the lower bound in \eqref{eq:density} yields
\begin{equation}\label{eq:var}
 \eps^{-2}\iint_{|t-s|\le\eps}|v(s)-v(t)|\dd s\dd t\to0 .
\end{equation}
Divide the interval into $\lceil 2/\eps\rceil$ equal cells. The sum of the
absolute differences of consecutive cell averages is bounded by a fixed
multiple of the left side of \eqref{eq:var}, by averaging on adjacent cells.
The functions $v$ are equicontinuous, so the cell oscillations tend uniformly to
zero. It follows that $\osc v\to0$. Finally $C$ vanishes precisely on the
diagonal and is positive elsewhere. The unique optimum is diagonal, so
Lemma~\ref{lem:basic} gives $f_\eps+g_\eps\to0$ uniformly on the diagonal.
The mean normalization now proves both assertions.
\end{proof}

\smallhead{A short example}
For $0<r\le1$ let $B(r)=\frac14\sin(\log\log(\ee/r))$. The continuous extension
of
\[
 C(s,t)=|s-t|+(t-s)B(|s-t|)
\]
is Lipschitz since $rB'(r)$ is bounded. Use
$p_\eps(t)=B(\eps)(t-1/2)$. On $\delta\eps\le r\le M\eps$,
$|B(r)-B(\eps)|\to0$ uniformly for every $\delta>0$. On $r<\delta\eps$
the scaled error is at most $\delta/2$. This proves \eqref{eq:local}.
The plans converge to the diagonal, the normalized first potentials have
the entire interval $\{t\mapsto z(t-1/2): |z|\le1/4\}$ as cluster set,
and there is no full LDP. The next section achieves this freedom for a
fixed smooth cost, including the ordinary quadratic cost in dimension three.

\section{Prescribing the dual limits in dimension three}\label{sec:area}

Let $\mathcal B$ be the set of real functions on $[0,1]$ with integral zero
and Lipschitz constant at most one, given the uniform topology.

\begin{thm}\label{thm:rough}
Let $c$ be $C^2$ near a point at which the mixed Hessian has rank at least
three. Fix arbitrarily small neighborhoods of its two coordinates.
For any nonempty compact connected $K\subset\mathcal B$, there exist two
embeddings $X,Y$ of $[0,1]$ in the respective neighborhoods, each satisfying
\[
 c_0\sqrt{|s-t|}\le |X(s)-X(t)|\le C_0\sqrt{|s-t|}
\]
and likewise for $Y$, with the following properties. Use the pushforwards
of Lebesgue measure as marginals.
\begin{enumerate}
\item The unique optimal coupling is the law of $(X(t),Y(t))$.
\item In these parameters the joint uniform cluster set of the normalized
potentials is exactly
\begin{equation}\label{eq:dualset}
 \{(f_*- \kappa p,\,g_*+\kappa p):p\in K\}
\end{equation}
for fixed continuous $f_*,g_*$ and $\kappa>0$.
\end{enumerate}
In particular the full LDP fails whenever $K$ has more than one point.
\end{thm}

The main construction takes place along a curve whose squared chord lengths
are comparable to parameter increments. On each dyadic interval we make a
small excursion that fixes one integral exactly. The accumulated integrals
determine the part of the local cost which changes sign under reversal.

\subsection{Two elementary constructions}
\begin{lem}\label{lem:chain}
A nonempty compact connected subset of a metric space is the cluster set of
a sequence in it whose successive distances tend to zero. For
$K\subset\mathcal B$ as above one can take a sequence $p_n\in\mathcal B$,
$p_0=0$, with cluster set $K$ in the uniform metric and
$\Lip(p_n-p_{n-1})\to0$.
\end{lem}
\begin{proof}
At stage $j$ visit a finite $1/j$-net, connecting the previous point and all
visits by finite $1/j$-chains in the set. The equivalence classes for chain
reachability are relatively open, so connectedness suffices. Repeat points
if needed. For the second assertion insert $j$ equally spaced linear interpolation
steps on each segment at stage $j$, including an initial connection from zero.
Convexity preserves membership in $\mathcal B$. The interpolated points have
uniform distance tending to zero from $K$, and each new difference has
Lipschitz constant at most $2/j$.
\end{proof}

\begin{lem}[A concrete snowflake arc]\label{lem:snow}
There is a map $U:[0,1]\to\R^3$ and constants $0<m<M$ such that
\begin{equation}\label{eq:snow}
 m\sqrt{|s-t|}\le |U(t)-U(s)|\le M\sqrt{|s-t|}.
\end{equation}
\end{lem}
\begin{proof}
We give a construction so that the ambient dimension is explicit.
Take an even integer $k\ge100$, $N=2k^2$. Before scaling, follow the integer
$x$-axis from $0$ to $N$. At each of the $N/2$ levels
$N/4\le x<3N/4$ replace its one vertex by a path in the $yz$ grid
$\{0,\dots,2k-1\}^2$ visiting $4k^2-1=2N-1$ vertices. Use the row-by-row
snake from $(0,0)$ with its last vertex omitted, reversing the path on
alternate levels. Consecutive levels join by unit steps in $x$ and the
last path ends at $(0,0)$. The path is simple and has exactly
$N+(N/2)(2N-2)=N^2$ unit edges.

Scale by $1/N$ and replace each segment recursively by the same pattern,
using a fixed similarity for each first-level segment with the prescribed
ordered endpoints. The closed double cone
\[
 0\le x\le1,\qquad |(y,z)|\le\tfrac14\min(x,1-x)
\]
contains all its first-level images. For the straight parts on the axis this
follows by inclusion of the axial intervals. In the middle the transverse
distance is at most $2\sqrt2 k/N+1/(8N)$ and the axial distance from either
end is at least $1/4-2/N$, which suffices. Images at nonadjacent segments
are separated by at least $3/(4N)$ since the lattice edges have distance at
least $1/N$ and each cone has transverse radius at most $1/(8N)$.
Adjacent cones meet only at their common vertex. The angle there between
any two rays into the two cones is at least $\pi/2-2\arctan(1/4)>0$.

Parametrize the limit by equal subintervals of length $N^{-2}$ at each
subdivision. The piecewise replacement operator on continuous paths with
fixed endpoints is a contraction in sup norm, so this gives a continuous
self-similar map. At either endpoint distance is comparable to the square
root of parameter distance, by stripping off repeated first or last
subintervals and using positive separation from that endpoint on the
other first-level cones. For two distinct parameters strip off their common
initial intervals. Nonadjacent children then give the bounds by separation
and bounded diameter. For adjacent children the angle estimate compares
the chord length with the sum of distances to the common vertex, and the
endpoint estimate gives the desired square root. Both sides scale by $1/N$
per stripped level.
\end{proof}

\subsection{A prescribed antisymmetric increment}
In the next lemma $U$ is fixed as above, and all implicit constants may
depend on it. Write $\Delta F=F(t)-F(s)$, $r=|t-s|$, and for $0<r\le1/2$
choose $N(r)$ by $2^{-N(r)-1}<r\le2^{-N(r)}$.

\begin{lem}\label{lem:area}
For the sequence of Lemma~\ref{lem:chain} and any $\delta>0$ there is a
vector-valued $W$ with $\|W\|_\infty+[W]_{1/2}\le C\delta$ and a continuous
real function $L$ such that
\[
 A_0(s,t)=U(s)\cdot W(t)-W(s)\cdot U(t)-\Delta L
\]
satisfies, uniformly,
\begin{equation}\label{eq:A}
 |A_0(s,t)|\le C\delta r,\qquad
 A_0(s,t)=\delta\Delta p_{N(r)}+o(r)\quad (r\downarrow0).
\end{equation}
Here $[W]_{1/2}=\sup_{s\ne t}|\Delta W|/\sqrt r$.
\end{lem}

\begin{proof}
Set $b_n=\delta(p_n-p_{n-1})$, $d_n=\Lip(b_n)$, so $d_n\le2\delta$ and
$d_n\to0$. For $h=2^{-n}$ make $W_n$ piecewise linear, zero at all grid
points of mesh $h$, such that on every grid cell $I=[u,v]$
\begin{equation}\label{eq:increment}
 2\int_I U\cdot W_n'\dd x=b_n(v)-b_n(u),
 \quad \|W_n\|_\infty\le C d_n\sqrt h,\quad
 \Lip(W_n)\le C d_n/\sqrt h .
\end{equation}
Indeed, fix $0<\alpha<1/2$ with $2M\sqrt\alpha\le m/2$. Let $B$ be the
average of $U$ over the first $\alpha h$ minus the average over the last
$\alpha h$ in $I$. By \eqref{eq:snow}, $|B|\ge m\sqrt h/2$.
Ramp from zero to $B(b_n(v)-b_n(u))/(2|B|^2)$ in the first piece, hold
constant, then ramp back to zero in the last. This gives \eqref{eq:increment}.

The series $W=\sum_{n\ge1} W_n$ converges uniformly. For $h\ge r$ sum the
Lipschitz bounds times $r$, and for $h<r$ sum twice the sup bounds. These
geometric sums give $[W]_{1/2}\le C\delta$. Define
\[
 L_n(t)=2\int_0^t U\cdot W_n'\dd x-U(t)\cdot W_n(t)-b_n(t)+b_n(0).
\]
Importantly,
\begin{equation}\label{eq:cancel}
  \|L_n-U\cdot W_n\|_\infty\le C d_n h .
\end{equation}
To see this cancel the full cells by \eqref{eq:increment}. In the last
partial cell replace $U(x)$ by $U(x)-U(t)$ in the integral after subtracting
the second copy of $U(t)\cdot W_n(t)$. The integral error and the partial
increment of $b_n$ are both $O(d_n h)$. Thus $L=\sum_n L_n$ converges
uniformly.

Let $A_n$ denote the contribution from $W_n,L_n$. At coarse scales $h\ge r$,
\[
 A_n-\Delta b_n=\int_s^t
      (U(s)+U(t)-2U(x))\cdot W_n'(x)\dd x,
 \qquad |A_n-\Delta b_n|\le C d_n r\sqrt{r/h}.
\]
At fine scales $h<r$, \eqref{eq:cancel} gives
\[
 A_n=(U(s)-U(t))\cdot(W_n(t)+W_n(s))+O(d_n h),
 \qquad |A_n|\le C d_n r\sqrt{h/r}.
\]
The two error sums are $O(\delta r)$ and are $o(r)$ as $r\to0$, since
$d_n\to0$ and the weights decay geometrically in $|n-N(r)|$. The retained
increments telescope to $\delta\Delta p_{N(r)}$ (empty sum for $r>1/2$).
This proves \eqref{eq:A}.
\end{proof}

\subsection{From increments to a fixed smooth cost}
\begin{proof}[Proof of Theorem~\ref{thm:rough}]
For $c(x,y)=-x\cdot y$ the key identity can be read directly. Take
$x=U+W$, $y=U-W$. The symmetric cost after removing the diagonal terms is
$(|\Delta U|^2-|\Delta W|^2)/2$, and the antisymmetric cost is exactly
$U(s)\cdot W(t)-W(s)\cdot U(t)$. Subtracting $\Delta L$ gives the increment
of Lemma~\ref{lem:area}. Squared distance differs only by one-variable terms.

Here are details that work for any of the stated costs. Restrict to
three-dimensional affine slices through the point. In centered linear coordinates
and after removal of pure terms, arrange $c_{xy}(0,0)=-\mathrm{Id}$ and
$c(x,0)=c(0,y)=0$. Use $z=-c_x(x,y)$ as a coordinate instead of $y$.
The implicit function theorem gives $y=Y_0(x,z)$ with differential
$(\dot x,\dot z)\mapsto\dot z$ at zero. Put
\[
  x(t)=\tau(U(t)+W(t)),\quad z(t)=\tau(U(t)-W(t)),\quad
  y(t)=Y_0(x(t),z(t)),
\]
for a small fixed scale $\tau>0$. By \eqref{eq:snow} and the Hölder bound
on $W$, for sufficiently small $\delta$ and then $\tau$, both $x,y$ have
the two-sided bounds claimed in the theorem. In fact
$|\Delta y-\Delta z|\le o_{\tau\to0}(1)\tau\sqrt r$ uniformly by the
differential estimate. Undoing the linear coordinate changes gives the
embeddings $X,Y$.

Write $C_0(s,t)=c(x(s),y(t))$, $q(t)=C_0(t,t)$. Removing $(q(s)+q(t))/2$
leaves symmetric part
\[
 S(s,t)=\tfrac12(C_0(s,t)+C_0(t,s)-q(s)-q(t))
   =\tfrac12\tau^2(|\Delta U|^2-|\Delta W|^2)+o_{\tau\to0}(1)\tau^2 r
\]
by the rectangular increment formula. Hence $a_0\tau^2 r\le S\le b_0\tau^2 r$
for fixed $a_0>0,b_0<\infty$ independent of sufficiently small $\delta,\tau$.

For the antisymmetric part, the trapezoid rule in the $x$ variable gives
\begin{align*}
 \tfrac12(C_0(s,t)-C_0(t,s))
  &=\tfrac12\Delta q+\tfrac12(z(s)+z(t))\cdot\Delta x+E(s,t)\\
  &=\tfrac12\Delta(q+z\cdot x)
      +\tfrac12(z(s)\cdot x(t)-x(s)\cdot z(t))+E(s,t).
\end{align*}
For precision, in the first line the correction to $\Delta q/2$ is the
negative of the average of the two $x$ increments at $y(s)$ and $y(t)$.
Integrating their $x$ derivatives along the segment, the average differs
from the average of the two diagonal endpoint derivatives by at most
$C\omega(C\tau\sqrt r)\tau\sqrt r$. Here $\omega$ is a modulus of continuity
of the second derivatives. This follows by expanding $c_x$ to first order
at $(x(s),y(s))$ since the affine terms have exactly the same averages.
Consequently $|E|\le C\omega(C\tau\sqrt r)\tau^2r$.

Subtracting the one-variable difference
$\Delta((q+z\cdot x)/2+\tau^2 L)$ leaves the cost
$S+A$ with $A=\tau^2 A_0+E$. Choose $\delta$ and then $\tau$ small enough
that $|A|\le a_0\tau^2 r/4$ and $\delta\le a_0/4$.
Set $p_\eps=\tau^2\delta p_{N(\eps)}$ for $\eps<1/2$. Condition
\eqref{eq:local} follows from \eqref{eq:A}. Indeed for
$\zeta\eps\le r\le M'\eps$ the two dyadic indices differ by a bounded
amount for fixed $\zeta>0,M'<\infty$, and successive Lipschitz differences
tend to zero. For $r<\zeta\eps$ the scaled discrepancy is $O(\zeta)$.
Let $\zeta\downarrow0$.

Lemma~\ref{lem:track} now gives the claimed cluster set with
$\kappa=\tau^2\delta$, after restoring all one-variable terms and
normalizing. Every large dyadic index occurs. Positivity off the diagonal
gives uniqueness of the plan. Corollary~\ref{cor:ldp} gives the LDP assertion.
\end{proof}

\smallhead{Size of the family}
Taking $K=\mathcal B$ gives an infinite-dimensional convex set of limiting
pairs. More generally, any compact metric continuum can occur up to homeomorphism.
Indeed a countable dense sequence gives separating distance coordinates in
$[0,1]$ after rescaling. Encode these coordinates as slopes on disjoint
dyadic intervals of lengths $2^{-j}$, $j\ge1$, integrate starting at zero
and subtract the mean. This gives a continuous injection into $\mathcal B$
by summability of the interval lengths. Compactness makes it an embedding.
The constructed marginals are atomless, with connected supports and masses
of small balls centered there comparable to the square of the radius.

\section{Brownian interpolation and interior observations}\label{sec:paths}

Take compactly supported endpoints in $\R^d$ and $c(x,y)=|x-y|^2/2$.
Draw $(x,y)$ from $\pi_\eps$ and independently a standard Brownian bridge
$B^\circ$ from $0$ to $0$ in unit time. Consider the path
\[
  Z^\eps_t=(1-t)x+ty+\sqrt\eps\,B^\circ_t,\qquad 0\le t\le1 .
\]
This is the Brownian bridge mixture used in the dynamic Schrödinger problem
\cite{Kato}. We take the formula as the definition also for singular endpoints.
No finite entropy relative to an ambient Brownian path law is asserted in
that case.

\begin{thm}\label{thm:path}
At any single fixed time $0<t<1$, weak convergence of the interpolants is
equivalent to weak convergence of the endpoint plans. For any two fixed
times $0<s<t<1$, a full LDP for their joint distribution is equivalent to
uniform convergence of the normalized endpoint potentials. In dimension
at least three, one example has a unique weak path limit but fails to have
a full LDP at \emph{each} fixed interior time.
\end{thm}
\begin{proof}
Every weak cluster plan gives the path law of the corresponding straight
segments in the limit, since the bridge term tends to zero uniformly in
probability. On the union of the supports of any two optimal plans the
map $(x,y)\mapsto(1-t)x+ty$ is injective. Indeed crossed slack gives
$(x-x')\cdot(y-y')\ge0$, so the squared norm of the image difference is at
least $(1-t)^2|x-x'|^2+t^2|y-y'|^2$. The union is compact, so one interior
distribution recovers the cluster plan.

Along any convergent subsequence of potentials, the joint rate of the two
observations $z,w$ is
\begin{align}
  J_{s,t}(z,w)&= A_s^f(z)+\frac{|w-z|^2}{2(t-s)}+A_{1-t}^g(w),
   \label{eq:interior}\\
  A_h^f(z)&=\min_{x\in X}\{|x-z|^2/(2h)-f(x)\}, \nonumber
\end{align}
where the second endpoint uses $Y$ instead of $X$. This follows by the
product LDP for independent variables and contraction. The centered Gaussian
bridge cost for the two prescribed observations given $x,y$ is the sum of
the three quadratic travel costs over the successive time intervals minus
$|x-y|^2/2$, by the Gaussian increment density conditioned on the endpoint.
Adding the endpoint rate cancels this last term. The same calculation gives
$A_t^f(z)+A_{1-t}^g(z)$ at one time.

From \eqref{eq:interior} one recovers both $A$ functions up to opposite
constants. For $0<h<1$,
\[
 f(x)=\inf_z\{|x-z|^2/(2h)-A_h^f(z)\}.
\]
The right side is at least $f(x)$ by definition, with equality at
$z=(1-h)x+hy$ for any contact $(x,y)$, by the quadratic identity for a
broken segment and feasibility of the pair. Every $x\in X$ has a contact.
Thus normalization recovers the pair. Uniqueness of a full LDP rate along
subsequences proves the two-time equivalence.

For the last assertion use the quadratic construction of
Theorem~\ref{thm:rough} with $K=\{p(u)=b(u-1/2):0\le b\le1\}$.
The double cone in Lemma~\ref{lem:snow} shows that the linear functionals
with vectors $a=(-1/2,1,0)$ and $b=(1/2,1,0)$ have strict maxima on $U$ at
parameters $0,1$, respectively, with gaps bounded below by a positive constant
times the chord length to the corresponding endpoint. This persists for
$U+W$ and $U-W$ if $\delta$ is small, by \eqref{eq:snow} and the Hölder bound.
Since $a\cdot b>0$ there is a positive definite symmetric matrix $M$ with
$Mb=a$. For example in an orthonormal basis starting with $b/|b|$, prescribe
the first column and row and take a sufficiently large scalar block on the
orthogonal complement. Put $L=M^{1/2}$, $\theta=L b$. Apply $L$ to the
source and $L^{-1}$ to the target. This changes squared distance only by
one-variable terms, as it preserves the cross product $x\cdot y$. In direction
$\theta$, the exposed points now have source parameter $0$ and target
parameter $1$.

Two limiting pairs differing by the nonconstant linear member of $K$ yield
distinct one-time rates at each $t$. In fact as $z=R\theta$ with $R\to\infty$,
the minimizers in $A_t^f$ and $A_{1-t}^g$ tend to the respective exposed
points by compactness. Subtracting the minima for two pairs and bounding by
evaluation at either minimizer shows the difference of the rates tends, up to
sign, to $\kappa(p(1)-p(0))\ne0$. Opposite normalization constants cancel.
Uniqueness of the endpoint plan gives the stated weak path limit.
\end{proof}

The path laws themselves satisfy a full LDP exactly when the endpoint
potentials converge. Necessity follows by endpoint evaluation and
Corollary~\ref{cor:ldp}. Sufficiency follows from the same product and
contraction argument, now using Schilder's theorem and the continuous
centering map $B_t\mapsto B_t-tB_1$ for the bridge. The rate on absolutely
continuous paths with square integrable derivative and admissible endpoints
is $\frac12\int_0^1|\dot z_t|^2\dd t-f(z_0)-g(z_1)$, and is infinite otherwise.

\section{Distance on trees and on the plane}\label{sec:tree}

A real tree is a geodesic metric space in which any two points are joined
by a unique simple arc, isometric to an interval. This allows infinitely
many branch points. Here the cost is distance itself.

\begin{thm}\label{thm:tree}
For arbitrary Borel probabilities on a compact real tree, the entropic plans
and the normalized potentials on the supports converge as $\eps\downarrow0$.
There is a full LDP. The limiting potential difference along any oriented arc
is obtained by integrating the negative sign of the net mass that must cross
each cut in the forward direction, with zero integrand at balanced cuts.
\end{thm}

For a line, convergence of the plans is treated in Ley \cite{Ley}. The
following proof works by following the mass that survives successive cuts.
At a branch point it is necessary to remove a specific amount of mass from
the projected diagonal.

\subsection{Flows along an arc}
Let $\gamma$ be a cluster plan, hence optimal. Two paths in its support cannot
traverse a common segment of positive length in opposite directions. Swapping
the destinations would reduce the sum of costs by at least twice the segment
length, contrary to the crossed slack inequality. Fix an arc $I=[0,L]$
and denote nearest projection onto it by $P$. The complementary components
$C$ of the tree outside $I$ are open and countably many, each attached at
a single point $z_C\in I$. Paths from a component to its exterior pass
through its attachment. Paths from two of its points to the attachment
share a positive terminal segment, since otherwise their joining arc
would leave the component. Hence
\[
  \gamma(C\times C)=\min(\mu(C),\nu(C))=:m_C .
\]
Define the reduced measure
\[
  \eta=(P,P)_\#\gamma-\sum_C m_C\,\delta_{(z_C,z_C)}
\]
on $I^2$, with marginals $\alpha,\beta$ determined by the data. It is the
projection of the restriction excluding all same-component pairs.
For these remaining pairs the distance is the sum of the two heights above
$I$ and the distance between the projections.

For $s\le t$ write
\[
 H(s,t)=\eta([0,s]\times(t,L]),\qquad
 F(s)=\alpha([0,s])-\beta([0,s]).
\]
No two-way traffic through a cut gives $H(s,s)=F(s)_+$, including when
there is an atom at $s$. For $s\le z\le t$,
\begin{equation}\label{eq:markov}
 H(s,t)F(z)_+=H(s,z)H(z,t).
\end{equation}
Indeed on $\{P(x)\le z<P(y)\}$ the cost separates as
$d(x,z)+d(z,y)$, so \eqref{eq:scaling} restricts to a product measure
there. The rectangle identity passes to $\gamma$, as probabilities of
fixed Borel rectangles converge under weak convergence with fixed marginals.
This last fact follows by bounded continuous $L^1$ approximation of their
two indicators. Removing same-component pairs changes no such rectangle.

\begin{lem}\label{lem:traffic}
If $H(s,t)>0$, then for each $s<z\le t$ the diagonal atom is
\begin{equation}\label{eq:treeatom}
  \eta\{(z,z)\}=\frac{\alpha\{z\}\beta\{z\}}{F(z)+\beta\{z\}} .
\end{equation}
The reduced diagonal in $(s,t]$ has no nonatomic part.
\end{lem}
\begin{proof}
A path from the left of $z$ to strictly beyond $z$ occurs with positive mass.
At $z$ each component of the tree with $z$ removed can carry traffic through
$z$ in at most one direction. Collect components with net export on the
source side, those with net import on the target side, and include $\{z\}$
on both sides. Up to zero $\gamma$-mass, the product of those two sets is
exactly the set of paths through $z$, including paths starting or ending
there. Indeed any traffic entering and exiting the same component would
contradict the no-opposite-paths property. On this rectangle distance
separates through $z$, so $\gamma$ restricted there is a product by the
same limit argument as above. Its total mass is $F(z)+\beta\{z\}$, since
it comprises paths crossing to the right of $z$ from at or to its left,
and those ending at projected $z$ after the removal of internal pairs.
There can be no backward arrivals from the right, or backward departures
to the left, because there is strictly through-going forward traffic.
Among the through paths the row and column masses with projection $z$
are precisely $\alpha\{z\}$ and $\beta\{z\}$. This proves \eqref{eq:treeatom}.

For any Borel $B\subset (s,t]$ we have
\begin{equation}\label{eq:diag}
  H(s,t)\eta(B\times B)\le \alpha(B)\beta(B).
\end{equation}
Indeed take one pair $(x,y)$ with $P(x)\le s$, $P(y)>t$ and one pair
$(x',y')$ projecting into $B\times B$ outside the excluded same-component
pairs. Their distance sum is at least the sum after swapping destinations,
by the height decomposition and the triangle inequality on the arc.
For $\pi_\eps$ this bounds the product of the original densities by the
product after the swap. Integrating bounds the product of the two masses
by $\pi_\eps(P(x)\le s,P(y)\in B)\pi_\eps(P(x)\in B,P(y)>t)$, which is at
most $\beta(B)\alpha(B)$ in the limit since these are crossing events.
Convergence for the excluded countable union follows by truncation, the
tail bounded by the fixed marginal masses. This proves \eqref{eq:diag}.
Remove the atoms of $\alpha$ in $(s,t]$ and partition the remainder into
sets of arbitrarily small $\alpha$-mass. Summing \eqref{eq:diag} bounds the
remaining diagonal mass by an arbitrarily small number.
\end{proof}

\subsection{Uniqueness of the plan}
Compare two cluster plans and their reduced measures $\eta_1,\eta_2$.
If either $H_j(s,t)>0$ with $s<t$, then $F$ is bounded below by a positive
constant on $[s,t]$. Also the left-limit net flux $F(z-)$ is bounded below
by that constant for $s<z\le t$. We explain carefully why the diagonal
formula holds for \emph{both} plans, even before knowing positivity of the other
long crossing.

At any such $z$, positive $F(z-)$ and $F(z)$ force incoming traffic from
the left and outgoing traffic to the right. They rule out opposite traffic
as before. The through-$z$ product rectangle in Lemma~\ref{lem:traffic}
therefore exists for either plan, and gives both \eqref{eq:treeatom} and
strictly positive mass from strictly left to strictly right by the product
property. Thus for the second plan each interior $z$ also lies in a smaller
open interval whose endpoints have positive long crossing. Countably many
of these intervals suffice to cover $(s,t)$, so the diffuse diagonal vanishes
there for both plans by \eqref{eq:diag}. The atom at $t$ is covered by the
same vertex calculation.

For a partition $s=z_0<\cdots<z_m=t$, put $B_i=(z_i,z_{i+1}]$. By absence
of backward traffic at the right cut,
\[
 H_j(z_i,z_{i+1})
   =F(z_i)-\beta(B_i)+\eta_j(B_i\times B_i).
\]
Equation \eqref{eq:markov} gives $H_j(s,t)$ as $F(s)$ times the product of
$H_j(z_i,z_{i+1})/F(z_i)$. A sharper telescoping bound follows by propagating
the recursion one cut at a time. The previous long crossing is at most
$F(z_i)$ and each propagation factor is at most one, so
\[
 |H_1(s,t)-H_2(s,t)|\le
 \sum_i|\eta_1(B_i\times B_i)-\eta_2(B_i\times B_i)|.
\]
The two diagonal restrictions agree. All remaining terms together are bounded
by the two measures of the off-diagonal strip of width the mesh, tending
to zero. This proves equality of all $H$ values. Reverse the orientation
to treat the other direction.

For completeness these data determine the entire coupling. On a given
arc the $H$ values, the reversed crossings and fixed marginals determine
the joint distribution function of the two projections (use monotone
limits to change strict endpoints). In the tree choose a countable dense
set and on each joining arc a countable dense collection of interior cuts
of degree two that are atoms of neither marginal. Such cuts exist since
branch points are countable, each determined by a triple from the dense
set lying in different branches. Fix a root distinct from the chosen cuts
and use the open component beyond each cut away from the root. These sets
are nested or disjoint and separate points, since the cuts meet the interior
of every nontrivial arc. They generate the Borel sets, by the standard Borel
isomorphism theorem for a countable separating family. For any two cuts,
extend their joining arc a little beyond each cut. Membership on either side
is read from its projection except at the null cut points. A single cut
is treated on any arc across it. Thus the joint masses on products of the
generating sets are determined. Adjoin the empty set and the tree to get
a generating intersection-stable family. Uniqueness follows, and therefore
the full family of plans converges.

\subsection{The potentials on a tree}
Extend $f_\eps,g_\eps$ to the tree by the two integral formulas in
Lemma~\ref{lem:basic}. These extensions are $1$-Lipschitz. Along the fixed arc
set $D_\eps=(f_\eps-g_\eps)/2$. For almost every $z$ in its interior, the
two sides of the cut partition the tree up to a marginal-null point.
Write $A_-,A_+$ for the two integrals of
$\exp((f_\eps(x)-d(x,z))/\eps)$ against $\mu$ on the two sides, and
$B_-,B_+$ for the corresponding integrals with $g_\eps,\nu$. Differentiation
along the arc gives
\[
 D_\eps'(z)=
 \tfrac12\left(\frac{B_--B_+}{B_-+B_+}-
                    \frac{A_--A_+}{A_-+A_+}\right)
   =-\frac{F(z)}{(A_-+A_+)(B_-+B_+)},
\]
because $A_-B_+-A_+B_-$ is the exact excess of forward over reverse mass.
In particular $D_\eps'=0$ wherever $F=0$, up to a length-null set. This
property passes to derivatives of any uniform limit by weak-star convergence
of the bounded derivatives.

On a cut of positive net flow some optimal support path crosses forward.
The limiting extensions satisfy $f(z)\le d(z,y)-g(y)$ for every target
support point $y$, by the integral formula, and likewise on the other side.
Equality at a contact $(x,y)$ and the Lipschitz bound therefore force
$f(z)=d(z,y)-g(y)$ and $g(z)=d(x,z)-f(x)$ along its path. Away from the
exceptional cuts this gives $D'=-1$ at positive flow and $D'=1$ at negative
flow. Thus $D'=-\operatorname{sign} F$ almost everywhere on every arc.
On either marginal support $f+g=0$ by the same contact calculation.
The path integrals and normalization determine the pair on the supports.
This proves Theorem~\ref{thm:tree}, including the LDP by Corollary~\ref{cor:ldp}.
\hfill$\square$

\subsection{Euclidean distance already fails in two dimensions}

\begin{thm}\label{thm:distance}
For the cost $|x-y|^p$ with any $p\ge1$, convergence of entropic plans for
\emph{all} compactly supported marginals in $\R^d$ holds exactly when $d=1$.
For $p=1$ a counterexample has both supports on two line segments each,
with the two supports a positive distance apart.
\end{thm}
\begin{proof}
For $p>1$ the strictly convex difference cost on the line has the usual
increasing coupling by the strict rectangle inequality, including across zero.
Off the diagonal its mixed Hessian is invertible, so Theorem~\ref{thm:plane}
applies in higher dimensions. For $p=1$ the line is covered by
Theorem~\ref{thm:tree}.

In the plane use the bit law $\rho$ of Section~\ref{sec:primal} and put
half the source mass on each $(s,i)$, $i=0,1$, and half the target mass
on each $(t,j)$, $j=2,3$, using $\rho$ in the first coordinate throughout.
After subtracting $j-i$ the slack is
\[
  \sqrt{(j-i)^2+(t-s)^2}-(j-i)
    =\frac{(t-s)^2}{2(j-i)}+O(|t-s|^4).
\]
The entire two-by-two graph is allowed. At temperatures $l_n l_{n-1}$
the branch law tends to independent uniform choices. At $l_n^2/R$ for fixed
$R>0$ the two-bit calculation in Section~\ref{sec:primal} gives the scaling
of the matrix with entries $M_R(j-i)=1+\exp(-R/(2(j-i)))$. All the leakage
bounds apply with fixed multiplicative constants. The log odds ratio
$2\log M_R(2)-\log M_R(1)-\log M_R(3)$ vanishes at $R=0$ and has derivative
$1/12$ there. Thus for small fixed positive $R$ this is a different limiting
branch law.
\end{proof}

The measures in this construction are transversely singular. In particular
this example lies outside the density assumptions of Nutz and Zhong
\cite{NZ}. Here the dual pair does converge. Indeed on all contact pairs
with a fixed parameter $s$, both rows meet both columns in an optimal plan
with independent branch choices. The common difference of any two limiting
pairs is a function of $s$ alone, with increments bounded by a constant times
$|s-t|^2$ by the crossed slack estimate on one branch pair. Apply
Lemma~\ref{lem:sard} and Lemma~\ref{lem:gap}.

\section{An inverse problem for a fixed zero set}\label{sec:univ}

We now fix all the marginal measures, and even the entire set of zero-cost
tuples. Only the cost away from that set is variable. In this setting one
can classify \emph{all} possible cluster sets of the primal plans.

Let $X=\prod_{i=1}^k X_i$ be a product of compact metric spaces carrying
probabilities $\mu_i$, at least two of which are atomless. Set
$\lambda=\bigotimes_i\mu_i$ and let $\Pi$ denote the couplings of all $k$
marginals. For a closed relation $Z\subset X$ put
$\mathcal F_Z=\{\gamma\in\Pi:\gamma(Z)=1\}$.

\begin{thm}[Exact realization]\label{thm:univ}
Assume $\lambda(Z)=0$ and $\mathcal F_Z\ne\varnothing$. As $c$ varies over
nonnegative continuous functions with zero set exactly $Z$, the possible
weak cluster sets of the entropic minimizers are precisely the nonempty
compact connected subsets of $\mathcal F_Z$. If the spaces are compact
smooth manifolds, the same statement holds with $c$ required to be
$C^\infty$ and flat to all orders on $Z$.
\end{thm}

Necessity follows as in Lemma~\ref{lem:basic}. In the multi-marginal case
compactness, lower semicontinuity of entropy and strict convexity give
existence, uniqueness and continuity at positive temperature by comparison
with any finite-entropy competitor. Approximation by product cells is
unchanged. This is the compactness obstruction seen for two marginals in
\cite{Gwozdz}. The content here is its sufficiency with prescribed $Z$.

\subsection{Small sets with exactly the right marginals}

\begin{lem}\label{lem:core}
Given $\gamma\in\mathcal F_Z$, an open neighborhood $V$ of $Z$ and $\eta>0$,
for every sufficiently small $a>0$ there is a compact $B\subset V$ of
$\lambda$-mass $a$ for which $\rho=\lambda|_B/a$ belongs to $\Pi$ and has
bounded Lipschitz distance at most $\eta$ from $\gamma$.
\end{lem}
\begin{proof}
Use a product metric given by the maximum of bounded compatible metrics.
Take finite Borel partitions in each coordinate of small diameter with
null boundaries (use a finite cover by balls with null boundary and successive
differences). Take diameters below $\eta$ and small enough that closures of
all product cells $Q$ with $\gamma(Q)>0$ lie in $V$. Such cells have positive
$\lambda$-mass by the marginal condition. Write
$\alpha_Q=a\gamma(Q)/\lambda(Q)$, which is less than one for sufficiently
small $a$.

On each of the first two atomless coordinate cells of positive mass choose
a continuous real function uniform on $[0,1]$ under the normalized restriction.
For completeness, on any compact metric space with an atomless probability
there exists a continuous function with nonatomic distribution. Take
a uniformly convergent sum of a countable separating family of continuous
functions bounded by one, with independent uniform coefficients in
$[0,2^{-j}]$. For each pair of distinct points equality has probability
zero by conditioning on the other coefficients. Fubini gives zero collision
probability for almost every choice of function. Applying its continuous
distribution function gives the required uniform variable. This argument
applies to the normalized cell restriction considered on the ambient compact
space, so the resulting function is continuous even at the cell boundary.

Denote these two variables by $u,v$. Inside $Q$ retain the band
$(u+v)\bmod 1\in[0,\alpha_Q]$ on the unit circle. Its conditional probability
given \emph{any one} coordinate is $\alpha_Q$ under the product law in $Q$.
Take the finite union over positive cells and close it. This adds only a
null set, since the cell boundaries and the preimages in the cells of the
two endpoints of each band are null. The resulting $B$ has mass $a$, and
the normalized restriction gives cell mass $\gamma(Q)$ with the original
conditional one-coordinate marginals in each cell. Summing gives the desired
marginals. Matching the coarse cell masses gives the distance bound.
\end{proof}

\subsection{One cost that controls every intermediate temperature}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:univ}]
Choose $\gamma_n$ in the desired continuum by Lemma~\ref{lem:chain}, using
bounded Lipschitz distance. Starting with $V_0=X$, apply Lemma~\ref{lem:core}
inside $V_{n-1}\cap\{\dist(\cdot,Z)<1/n\}$ with tolerance $1/n$.
Write $B_n,a_n,\rho_n$ for the sets, masses and couplings, choosing
$a_n/a_{n-1}\le 2^{-n}$, $a_0=1$. By regularity and $\lambda(Z)=0$ choose
open sets
\[
  B_n\cup Z\subset V_n\subset\overline V_n\subset O_n
    \subset V_{n-1}\cap\{\dist(\cdot,Z)<1/n\},\qquad
  \lambda(O_n)\le(1+1/n)a_n .
\]
Choose $0\le\psi_n\le1$ equal to one on $\overline V_n$ and zero outside
$O_n$, continuous or smooth as appropriate.

Choose $L_n\uparrow\infty$ so that $\ee^{-L_n}\le a_{n+1}/(n+1)$.
Choose positive levels $t_0>t_1>\cdots\to0$ so small successively that
$L_n t_n/t_{n-1}\le 1/n$ and
\begin{equation}\label{eq:costseries}
 c=\sum_{n\ge1}(t_{n-1}-t_n)(1-\psi_n)
\end{equation}
converges in the desired topology. In the smooth case it suffices to impose
$t_{n-1}\|1-\psi_n\|_{C^n}\le2^{-n}$, possible since all the cutoffs are
already fixed. The resulting cost vanishes exactly on $Z$, and in the
smooth case all jets vanish there by termwise differentiation.

For $\beta=1/\eps$ put $w_0=\ee^{-\beta t_0}$ and
$w_j=\ee^{-\beta t_j}-\ee^{-\beta t_{j-1}}$ for $j\ge1$.
These are nonnegative and sum to one. With $B_0=O_0=X$ and $\rho_0=\lambda$,
the nested cutoffs give
\begin{equation}\label{eq:sandwich}
  \sum_{j\ge0} w_j\ind_{B_j}\ \le\ \ee^{-\beta c}\
       \le\ \sum_{j\ge0} w_j\ind_{O_j}.
\end{equation}
Indeed membership in $B_j$ forces $c\le t_j$, and being outside $O_{j+1}$
forces $c\ge t_j$. For the lower bound one sums up to the largest index
of membership, also allowing an infinite supremum. The $B_j$ need not
be nested.

Write $D=\sum w_j a_j$, $Z_\beta=\int\ee^{-\beta c}\dd\lambda$.
The lower sum in \eqref{eq:sandwich} normalized by $D$ is the density of
an \emph{exact} coupling $Q_\beta=\sum (w_j a_j/D)\rho_j$. For the normalized
Gibbs law $P_\beta=\ee^{-\beta c}\lambda/Z_\beta$ we thus have
\begin{equation}\label{eq:project}
 \KL(\pi_\eps\Vert P_\beta)
 \le \KL(Q_\beta\Vert P_\beta)\le \log(Z_\beta/D).
\end{equation}
The first inequality is exactly the entropic minimization and the second
is pointwise domination.

To control all temperatures, put $\beta_n=L_n/t_{n-1}$.
For $\beta_n\le\beta\le\beta_{n+1}$ one has
\[
 \sum_{j<n}w_j\le\ee^{-L_n},\qquad
 \sum_{j>n+1}w_j\le 1-\ee^{-L_{n+1}t_{n+1}/t_n}=o(1).
\]
In particular $D\ge(1-o(1))a_{n+1}$. In the \emph{weighted} sum for $D$
the early terms contribute at most $a_{n+1}/(n+1)$ and the late terms at
most $a_{n+2}$. Both are $o(D)$, uniformly in the interval. From
\eqref{eq:sandwich} we conclude $Z_\beta/D\to1$. Equation \eqref{eq:project}
and Pinsker's inequality give
$\|\pi_\eps-Q_\beta\|_{\rm TV}\to0$.
Hence throughout this interval the plan is weakly close to a convex
combination of $\rho_n$ and $\rho_{n+1}$. Both are within vanishing bounded
Lipschitz distance of $\gamma_n$. The plan thus tracks $\gamma_n$ on the
entire interval, which proves exact equality of the cluster sets.
\end{proof}

\begin{cor}[Generic accumulation on the full face]\label{cor:generic}
Under the hypotheses of Theorem~\ref{thm:univ}, a residual set of nonnegative
continuous costs with zero set $Z$ has cluster set $\mathcal F_Z$. The same
holds in the relative $C^\infty$ topology for costs flat on $Z$ on compact
smooth manifolds.
\end{cor}
\begin{proof}
In either case the cost space is Baire. It is the intersection of countably
many relatively open positivity conditions on the compact sets at distance
at least $1/j$ from $Z$, inside the closed nonnegative cone of functions
vanishing on $Z$ (flat there in the smooth case).
For each point of a countable dense subset of $\mathcal F_Z$, each tolerance
$1/m$ and each $N$, require a visit within that tolerance for some
$0<\eps<1/N$. This is open by continuity in the cost. It is dense as follows.
Fix a cost $c$ and one realizing the whole face, $c_*$, which exists by
convexity of $\mathcal F_Z$ and Theorem~\ref{thm:univ}. Replace $c$ by $c_*$
near $Z$ using a cutoff, keeping $c$ outside a shrinking neighborhood. This
converges to $c$ in the required topology. For the smooth assertion use
cutoffs equal to one within distance $r$ and supported within distance $3r$
with derivatives of order $j$ bounded by $C_jr^{-j}$. Such cutoffs follow
by smoothing the indicator of an intermediate neighborhood in finitely many
charts with a sufficiently small fixed multiple of $r$ as smoothing radius
and using a partition of unity. Flatness gives decay of every derivative of
$c-c_*$ faster than every power of $r$ there, by Taylor's theorem.

For each fixed glued cost the proof of \eqref{eq:project} still works.
Indeed on a fixed neighborhood of $Z$ the Gibbs densities before normalization
agree. Outside it their integrals are exponentially small in $\beta$ by
positivity and compactness. This is $o(D)$, since $Z_\beta/D\to1$ for $c_*$
and $Z_\beta$ decays subexponentially by the positive mass of every sublevel
neighborhood, or by the sets $B_j$. For the lower sum start at a fixed
$j_0$ so large that all later $B_j$ are inside the region of agreement.
This removes only exponentially small weight and leaves an exact coupling
after normalization. The same full cluster set follows. Thus each visit
condition is dense and their intersection proves the assertion.
\end{proof}

\smallhead{Example with an infinite-dimensional optimal face}
Take both marginals to be uniform on the two-dimensional torus, with
coordinates $(s,x)$ and $(t,y)$. Fix $Z=\{s=t\}$. Every optimum draws
$s=t$ uniformly and then uses an arbitrary measurable family of couplings
of the two uniform circle laws in $x,y$. There is a single smooth cost
whose entropic plans accumulate on all of these optima. Another cost with
the identical zero set and identical jets there can select any specified
one of them. One can also choose a nonconvex continuum, for instance the
circle of plans $t=s,\ y=x+\theta$ for a constant angle $\theta$.

\section{What a weak LDP determines}\label{sec:polish}

The remark before Proposition 4.5 in Nutz and Wiesel \cite{NW} asks how far
one can extend the converse from large deviations to convergence of potentials.
Here is a version for the full Polish setting in the $L^1$ topology. Compact-set
upper bounds suffice. The failure of the reverse implication below occurs
already for a bounded cost.

Let $X_i$ be Polish spaces with full-support probabilities $\mu_i$,
$1\le i\le k$, $2\le k<\infty$, and $\lambda=\bigotimes_i\mu_i$. Let
$c\ge0$ be finite, continuous and in $L^1(\lambda)$. We use the usual
integrable Schrödinger potentials, normalized with zero integral on the first
$k-1$ factors, so that
\[
  \pi_n=\exp((H_n-c)/\eps_n)\lambda,\qquad
  H_n(x)=\sum_i f_{i,n}(x_i),\qquad \eps_n\downarrow0.
\]
Only this factorization with integrable functions and the fixed marginal
equations are needed. In particular the proof applies to the two-marginal
setting of \cite{NW}. A weak LDP has the open lower bound and compact upper
bound, with a lower semicontinuous rate $I$ allowed to take the value $+\infty$.

\begin{thm}\label{thm:polish}
If the plans satisfy a weak LDP at speed $1/\eps_n$, then there are normalized
Kantorovich potentials $f_i$ such that
\[
  f_{i,n}\to f_i\ \text{in } L^1(\mu_i),\qquad
  I(x)=c(x)-\sum_i f_i(x_i)\quad\text{for all }x.
\]
Here the representatives can be taken upper semicontinuous with values
in $[-\infty,\infty)$ and are finite almost everywhere. If $I$ is finite
everywhere these representatives are real valued everywhere.
\end{thm}

\begin{proof}
\emph{Local form of the rate.}
Use a maximum product metric, so balls are rectangles. For every $x$,
\begin{equation}\label{eq:localrate}
 \lim_{r\downarrow0}\limsup_n \eps_n\log\pi_n(B_r(x))
 =\lim_{r\downarrow0}\liminf_n \eps_n\log\pi_n(B_r(x))=-I(x).
\end{equation}
The lower bound is immediate. If the upper bound fails, there are $r_j\to0$
and a subsequence giving an exponent strictly above $-I(x)$ by a fixed
threshold (or above a fixed finite threshold if $I(x)=\infty$).
Choose compact subsets $C_j$ of these balls capturing at least half the
corresponding mass. For every $m$, $\{x\}\cup\bigcup_{j\ge m} C_j$ is compact,
by the shrinking radii. Apply the compact upper bound there and then let
$m\to\infty$, using lower semicontinuity at $x$. This gives a contradiction.

The measures $\Lambda_n=\ee^{c/\eps_n}\pi_n$ are products with factors
$\ee^{f_{i,n}/\eps_n}\mu_i$. On sufficiently small balls the cost is bounded.
By \eqref{eq:localrate} the corresponding local log masses of $\Lambda_n$
have both limits $H(x)=c(x)-I(x)$. By tightness of couplings with fixed
marginals, there is a weak cluster plan $\gamma$. Its support has $I=0$
by \eqref{eq:localrate} and the open-set inequality for weak convergence.
Fix $z$ in this support and let $z[i:u]$ denote replacement of its $i$th
coordinate by $u$. Products of equal-radius rectangle masses satisfy
\[
 \Lambda_n(B_r(x))\Lambda_n(B_r(z))^{k-1}
     =\prod_i\Lambda_n(B_r(z[i:x_i])) .
\]
Taking scaled logarithms and the two local limits gives
\begin{equation}\label{eq:anchored}
 H(x)+(k-1)H(z)=\sum_i H(z[i:x_i]).
\end{equation}
Indeed when the terms are finite one can bound the limsup and liminf of
each sum by the sums of individual bounds, with arbitrarily small errors
as $r\to0$. If any term has limit $-\infty$, all the others are locally
bounded above, so the entire side has that limit.

\emph{Identification.}
Equation \eqref{eq:anchored} writes $H=\sum f_i$ with upper semicontinuous
summands, initially with arbitrary allocation of the constant.
They are finite on the coordinate projections of $\st\gamma$, hence almost
everywhere. They have integrable positive parts, since $H\le c$ and for
each $i$ one can fix the other coordinates at finite values of their
summands with an integrable cost slice by Fubini. On $\gamma$ the sum equals
$c\ge0$, so negative parts are integrable as well. Normalize the resulting
potentials. Feasibility $H\le c$ and equality on $\gamma$ give optimality.

\emph{Convergence.}
From any subsequence extract a further one with $\eps_n\le1/n$ after
relabelling. We claim $\limsup_n H_n\le H$ $\lambda$-almost everywhere.
For a rational $q$ and each $x$ with $H(x)<q$, there is a ball $B$ about $x$
and $\xi>0$ with $\Lambda_n(B)\le\exp((q-\xi)/\eps_n)$ eventually.
Cover $\{H<q\}$ by countably many such balls, using second countability.
Since $\Lambda_n=\ee^{H_n/\eps_n}\lambda$,
$\lambda(B\cap\{H_n\ge q\})\le\exp(-\xi/\eps_n)$ there. Borel--Cantelli
and countably many $q$ give the claim.

Finally, $m_n=\int H_n\dd\lambda=\int c\dd\pi_n+\eps_n\KL(\pi_n\Vert\lambda)
\ge\int H\dd\lambda\ge0$. This identity is legitimate because
$H_n$ is integrable under $\pi_n$ by the marginals, and the negative
part of the log density is integrable under $\pi_n$, which also implies
integrability of $c$ there. Jensen's inequality in each marginal equation gives
\[
 H_n(x)\le\sum_i\int c(x_i,x_{-i})\dd\mu_{-i}(x_{-i})-(k-1)m_n
 \quad\text{almost everywhere}.
\]
Thus $(H_n-H)_+$ is dominated by an integrable function and tends to zero
almost everywhere along the extraction. Its integral controls that of
$(H_n-H)_-$ by the bound on $m_n$. This proves $L^1$ convergence of the
sums, and conditional integration under the product law recovers the normalized
summands. The extraction argument yields convergence along the original
sequence.
\end{proof}

\subsection{Converging potentials without even a weak LDP}

\begin{prop}\label{prop:count}
There are a compact countable source, a countable discrete target and a
continuous cost in $[0,1]$ for which the plans converge in total variation
and the potentials in $L^1$, but no weak LDP holds.
\end{prop}
\begin{proof}
Give the positive integers weights $p_i>0$ summing to one. Use the same weights
on $x_i=1/i$ with limit point $0$ of mass zero and on the discrete labels $i$.
The cost is zero on $(x_i,i)$ and one elsewhere, including at the limit point.
It is continuous. Put $B=1/\eps$, $r=\ee^{-B}$. By symmetry on the labels
the density is $b_i b_j$ on the diagonal and $r b_i b_j$ off it, where
\begin{equation}\label{eq:count}
 1=(1-r)p_i b_i^2+r T b_i,\qquad T=\sum_i p_i b_i.
\end{equation}
These equations follow from symmetric scaling, or directly by choosing
the positive roots for a given $T$ and solving the continuous decreasing
fixed-point equation on $T>0$. The right side in this fixed-point equation
is at most $1/(rT)$ and bounded below near zero by any single term.
One has $1\le T\le r^{-1/2}$ by integrating the density and bounding the
kernel between $r$ and one. For each fixed label $b_i\to p_i^{-1/2}$.
Also $b_i\le1/r$ and $1\le b_i^2+b_i$, so the symmetric potentials
$\eps\log b_i$ converge in $L^1$ to zero. This also holds after normalization.
The diagonal probabilities converge pointwise to $p_i$ and sum in the limit
to one, giving total variation convergence.

Choose $S_1=16$, $S_{j+1}=S_j^4$. For each $j$ give a block of
$\lceil\exp(2S_j)\rceil$ consecutive labels total mass $\exp(-\sqrt{S_j})$
divided equally, reserving label $1$ for the remaining positive mass. At
$B=S_j$ each label in block $j$ has $p_i\le r^2$. By \eqref{eq:count} and
$T\le r^{-1/2}$, $b_i\ge1/(2\sqrt r)$ on this block. Thus
$\log T/B\to1/2$ along these temperatures. At $B=S_j^{3/2}$ the first
$j$ blocks and label $1$ contribute at most $O(j\exp(S_j))$ to $T$,
using $b_i\le((1-r)p_i)^{-1/2}$. The remaining contribution is
$O(\exp(B-S_j^2))$ by $b_i\le1/r$. Thus $\log T/B\to0$ on this sequence.

The compact open rectangle $(X\setminus\{x_1\})\times\{1\}$ has mass
$r p_1 b_1(T-p_1 b_1)$. The last factor is bounded below for large $B$
by any fixed label other than $1$. Its scaled log probability has two
limits, $-1/2$ and $-1$. A weak LDP forces a single limit on a compact open
set, which proves the assertion.
\end{proof}

The obstruction here concerns the compact upper and open lower bounds
together. Failure of the upper bound on noncompact closed sets is a different
issue, studied in \cite{GwozdzTail}.

\section{What the formal proof checks}\label{sec:formal}

The \href{https://github.com/Aky-lab/entropic-transport-thresholds/tree/v1.1/lean}{companion Lean project and its replay guide}
give the formal statements and the pinned dependencies. The project proves the positive planar result for squared
distance directly from the marginal equations. Its parameter spaces are
arbitrary compact metric spaces with full-support Borel probabilities.
Each space has two continuous real coordinate functions. The coordinates
need not be injective. For example, on a line take the second coordinate
identically zero. The normalization is $f(x_0)=0$ for a fixed source point.
Changing to mean zero is a continuous operation on pairs in the uniform norm.

\smallhead{Statements}
In the namespace \texttt{Selection}, \texttt{planarTheorem} proves existence
and uniqueness of the continuous normalized pair at every inverse temperature
$b>0$, feasibility of a limiting pair, and uniform convergence for all real
$b\to\infty$. With $I=c-f-g$ for that limit, \texttt{planarLDP} proves the
following exponential bounds on integrals of the solution density,
writing $P_b$ for integration against that density. Given $\eta>0$, for all
sufficiently large $b$,
\[
 P_b(A)\le \exp\{-b(a-\eta)\}
 \quad\text{for every Borel } A\text{ and every lower bound }a\text{ of } I|_A.
\]
For an open $U$ and $z\in U$, for all sufficiently large $b$ depending also
on $U,z$, one has $P_b(U)\ge\exp\{-b(I(z)+\eta)\}$. These are the bounds
of Corollary~\ref{cor:ldp} in exponential form.

\smallhead{A direct proof of existence}
Here is the alternative to Schauder used in the code. For a fixed $b=1/\eps$
use the two maps from Lemma~\ref{lem:basic}, $T=F G$ and
$S f=T f-T f(x_0)$. Both one-sided maps are nonexpansive in the sup norm.
If two inputs agree in order in one direction at some point and in the
opposite direction at some possibly different point, and the inputs differ,
the output distance is strictly smaller. Indeed the integral comparison
with the two extreme constant shifts is strict by full support, and the
output distance is attained by compactness.

Minimize $\|T f-f\|_\infty$ over the compact closure of the range of $S$.
The two inputs $T f,f$ satisfy the order condition, since $(T f,G f)$ and
$(f,G f)$ each define a density of total mass one. If $T f\ne f$, then
\[
  \|T(S f)-S f\|_\infty=\|T(T f)-T f\|_\infty<\|T f-f\|_\infty,
\]
where the equality uses commutation of $T$ with addition of constants.
This contradicts minimality. The fixed point yields a normalized solution.
The same strict inequality gives uniqueness.

\smallhead{Finding common contacts without a limiting plan}
Write $S_1,S_2$ for the slacks of two candidate limits. Their difference
is additive in the two variables, so its integral is fixed by the marginals.
Along a subsequence giving $S_i$, write $r_b$ for the prelimit slack.
The elementary inequality $r_b\exp(-b r_b)\le1/b$ and uniform convergence
give $\int S_i\,\mathrm dP_b\to0$, since feasibility gives $S_i\ge0$.
Comparing the two subsequences shows that both expected slacks tend to
zero on both subsequences.

Let $E=\{S_1=S_2=0\}$. For any continuous $w$ nonpositive on $E$ and
any $\eta>0$, compactness gives $w\le\eta+K_\eta(S_1+S_2)$. If $w$ is
additive, its fixed integral is therefore nonpositive. Taking positive
tests on the individual factors shows that both projections of $E$ are
surjective. For clopen sets whose indicators agree on $E$, apply the
same argument to both signs of their difference. The crossing masses are
equal. Comparing exponential integrals across the cut now proves the
balance used in Lemma~\ref{lem:gap}. The grid proof of Lemma~\ref{lem:sard}
then forces agreement of the normalized candidates.

\smallhead{Boundary of the check}
The equivalence of the marginal equations with entropy minimization is the
short relative-entropy argument in Lemma~\ref{lem:basic}. It is outside
this formalization. The negative examples, the general mixed-Hessian
extension, and the remaining applications in this article are also outside
the check. The source bundle records the exact Lean and Mathlib versions
and the axiom reports for the main declarations.

\section{Scope and further questions}\label{sec:scope}

\smallhead{Regularity}
The planar counterexample uses a sparse parameter law. The spatial
arclength example uses smooth functions flat on a set of positive length.
Do plans converge for positive smooth densities on two smooth embedded
planar arcs? What changes for real analytic data?

\smallhead{Geometry of the dual}
For quadratic cost the midpoint criterion points to unrectifiable sets of
dimension at least two. Our example uses a two-dimensional arc. Which
compact midpoint sets guarantee dual convergence for every realization?
On connected supports the balanced cut condition alone is vacuous.

\smallhead{Inverse limits}
Theorem~\ref{thm:univ} varies a flat cost to prescribe limiting plans.
Theorem~\ref{thm:rough} varies the marginals to prescribe potential
differences. Which joint limits are possible for a fixed smooth cost
and a prescribed contact set?

\par\medskip
\noindent{\small\textbf{Contributions.} AI agents developed the arguments and wrote the manuscript under Akram Younso’s direction. Section~\ref{sec:formal} specifies the scope of the Lean supplement.}
\par\medskip
\noindent{\small\textbf{Research support.}
To support this work with AI model access or computing resources, please contact \href{mailto:AkramYounso@protonmail.com}{Akram Younso}.}

\end{document}